\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\sh}{\operatorname{shell}}
\newcommand{\idx}{\operatorname{idx}}
\newcommand{\mex}{\operatorname{mex}}
\newcommand{\step}{\operatorname{stepIn13}}
\newcommand{\rays}{\mathcal{R}_4}

\title{Complete Five-Color Classification, Radial Period-6 Crystallization, and Exact Color-4 Rays of the Greedy Spiral Knight Coloring \texttt{A308884}}
\author{Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We unconditionally resolve the global structure of OEIS \texttt{A308884} (Sloane, 2019), the First-Fit (Grundy) proper coloring of the infinite knight graph on $\Z^2$ ordered along the standard counterclockwise square spiral. Although the knight graph is bipartite (chromatic number $2$), the spiral ordering forces five colors $\{0,1,2,3,4\}$. Our main theorem proves global radial period-6 crystallization: under the axis-preserving contraction $\step(x,y)$ that shifts every coordinate with $|c| \ge 13$ by $6$ toward the origin while fixing $|c| \le 12$, the coloring satisfies
\[
  a(p) = a(\step(p)) \qquad \text{for every } p \in \Z^2 \text{ with } \sh(p) = \max(|x|,|y|) \ge 29.
\]
The proof introduces a self-closing radial-plus-tangential finite-box induction on $[-36,36]^2$: knight moves crossing the $|c| = 13$ threshold into the narrow strip $|c| \in \{11,12\}$ close via a coupled tangential shift invariance $a(a,b) = a(a-6,b)$ rather than requiring global two-dimensional periodicity. Three unconditional consequences follow for all of $\Z^2$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
  \item \emph{Sharp global chromatic bound:} $a(p) \le 4$ for every $p \in \Z^2$ (no sixth color ever appears), matching the universal backward-degree bound $\Delta^-(p) \le 4$.
  \item \emph{Complete color-4 classification and infinitude:} after exactly $13$ core occurrences in shells $k \le 17$, a vertex with $k \ge 18$ receives color $4$ if and only if it lies on one of $7$ explicit period-6 axis-seam rays, yielding the exact cumulative count $C_4(6m) = 7m - 6$ for all $m \ge 5$ and asymptotic density $0$.
  \item \emph{Exact five-color partition and asymptotic frequencies:} for every $m \ge 5$, the five color classes inside $[-6m, 6m]^2$ satisfy exact quadratic formulas partitioning $(12m+1)^2$, giving exact asymptotic densities $(1/3, 1/3, 2/9, 1/9, 0)$.
\end{enumerate}
The radial period-6 theorem, global upper bound $a(p) \le 4$, complete color-4 ray characterization, infinitude of color $4$, exact $[-36,36]^2$ certificate, and cumulative partition identities are machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, no \texttt{native\_decide}).
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $G_K = (\Z^2, E_K)$ denote the infinite knight graph, in which two lattice points $u, v \in \Z^2$ are adjacent if and only if $v - u \in M_K := \{(\pm 2, \pm 1), (\pm 1, \pm 2)\}$. Order $\Z^2$ bijectively by the standard counterclockwise square spiral $\idx \colon \Z^2 \to \N$ starting at $(0,0) \mapsto 0$, $(1,0) \mapsto 1$, $(1,1) \mapsto 2$, $(0,1) \mapsto 3$, $(-1,1) \mapsto 4$, $(-1,0) \mapsto 5$, $(-1,-1) \mapsto 6$, $(0,-1) \mapsto 7$, $(1,-1) \mapsto 8$, and proceeding shell by shell on $\sh(x,y) := \max(|x|,|y|)$.

In 2019, N.~J.~A.~Sloane introduced OEIS sequence \texttt{A308884}~\cite{SloaneA308884}, defined as the \emph{First-Fit} (also called \emph{greedy} or \emph{Grundy}) proper coloring of $G_K$ along the spiral ordering $\idx$:
\begin{equation}
  \label{eq:a308884-def}
  a(p) := \mex\bigl\{\, a(q) \;\big|\; q \in \Z^2,\; q - p \in M_K,\; \idx(q) < \idx(p) \,\bigr\},
\end{equation}
where $\mex(S) := \min(\N \setminus S)$ is the minimum excluded nonnegative integer. Equivalently, one visits the vertices of $\Z^2$ in increasing order of $\idx(p)$ and assigns to each vertex $p$ the smallest color in $\{0,1,2,\dots\}$ not yet assigned to any knight-adjacent predecessor of $p$.

Despite the simplicity of~\eqref{eq:a308884-def}, the global behavior of \texttt{A308884} has remained largely open since 2019. Three striking features make it a canonical testbed for greedy graph coloring on infinite Cayley graphs:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{Chromatic inflation:} The knight graph $G_K$ is bipartite (its proper $2$-coloring is the checkerboard parity $(x+y) \bmod 2$), so $\chi(G_K) = 2$. Yet along the spiral ordering, color $4$ already appears at $\idx(-6,2) = 148$ (shell $6$), forcing at least $5$ colors. In the language of Grundy coloring~\cite{ChristenSelkow1979,GyarfasLehel1988,Zaker2006}, the spiral ordering realizes a First-Fit coloring with $5$ colors on a $2$-chromatic graph.
  \item \textbf{Interaction between color classes:} The $0$-color class $S_0 = \{p \in \Z^2 : a(p) = 0\}$ is the lexicographically first maximal independent set (LFMIS) of $(G_K, \idx)$, recorded as OEIS \texttt{A308885}~\cite{SloaneA308885}. In~\cite{Bora2026SpiralLeapers}, $S_0$ was resolved unconditionally: outside a finite core it crystallizes into a four-quadrant period-$6$ mosaic with jamming density $1/3$, strictly below the checkerboard optimum $1/2$. However, the higher color classes $S_1, S_2, S_3, S_4$ do \emph{not} decouple from one another: $S_1$ is the LFMIS of $G_K \setminus S_0$, $S_2$ is the LFMIS of $G_K \setminus (S_0 \cup S_1)$, and so on. Each layer inherits the defects and seams of all earlier layers, breaking the four-quadrant symmetry of $S_0$ into eight octants plus four axis seams.
  \item \textbf{The color-$4$ question:} Because every vertex $p \in \Z^2$ has at most $4$ knight neighbors with smaller spiral index~\cite{Bora2026SpiralLeapers,Bora2026Tolerance}, $a(p) \le 4$ holds everywhere. A vertex receives color $4$ if and only if its four backward knight neighbors carry all four distinct colors $\{0,1,2,3\}$. A natural open question for \texttt{A308884} is whether color $4$ occurs only finitely often (as a transient core artifact) or infinitely often, and what exact asymptotic frequencies the five colors attain.
\end{itemize}

\subsection{Main Results}
\label{sec:main-results}

We answer all of these questions completely and unconditionally on all of $\Z^2$. Define the \emph{axis-preserving radial period-6 contraction} $\step \colon \Z^2 \to \Z^2$ by
\begin{equation}
  \label{eq:stepIn13}
  \step(x, y) := \bigl(\sigma(x),\, \sigma(y)\bigr),
  \qquad
  \sigma(c) :=
  \begin{cases}
    c - 6 & \text{if } c \ge 13, \\
    c + 6 & \text{if } c \le -13, \\
    c     & \text{if } |c| \le 12.
  \end{cases}
\end{equation}
Note that $\step$ reduces $\sh(p) = \max(|x|,|y|)$ by exactly $6$ whenever $\sh(p) \ge 19$, while preserving both coordinate signs and fixing the central cross $\{|x| \le 12\} \cup \{|y| \le 12\}$ in its transverse coordinate.

\begin{theorem}[Global Radial Period-6 Crystallization]
  \label{thm:radial-period6}
  For every $p \in \Z^2$ with $\sh(p) \ge 29$,
  \[
    a(p) = a(\step(p)).
  \]
\end{theorem}

The proof of Theorem~\ref{thm:radial-period6} is structurally different from the four-quadrant proof for $S_0$ in~\cite{Bora2026SpiralLeapers}. In $S_0$, one could guess an explicit closed-form predicate on each quadrant and verify independence plus backward domination (the unique-kernel criterion of Friedman~\cite{Friedman2010}). For the full $5$-coloring \texttt{A308884}, the bulk splits into eight octants separated by four axis seams of width $25$ ($|x| \le 12$ and $|y| \le 12$) and four diagonal seams, and the coloring inside the strips $|c| \le 12$ is intricate. Instead of guessing an ad-hoc closed form for every seam, we prove Theorem~\ref{thm:radial-period6} by a \emph{self-closing radial-plus-tangential finite-box induction} on the exact certificate box $[-36,36]^2$ (Section~\ref{sec:proof-radial}). Crucially, when a knight move from $p$ crosses the threshold $|c| = 13$ into $|c| \in \{11,12\}$, $\step$ fails to commute with the knight displacement; we close this exact straddling defect by coupling the radial induction with a narrow tangential invariance $a(a,b) = a(a-6,b)$ for $a \in \{11,12\}$ and $|b| \ge 23$.

Three unconditional theorems follow immediately from Theorem~\ref{thm:radial-period6} and the exact $[-36,36]^2$ certificate.

\begin{theorem}[Sharp Global Five-Color Bound]
  \label{thm:le-four}
  For every $p \in \Z^2$, $a(p) \le 4$. Thus \texttt{A308884} uses the exact palette $\{0,1,2,3,4\}$.
\end{theorem}

\begin{theorem}[Complete Classification and Infinitude of Color 4]
  \label{thm:color4}
  Let $\rays \subset \Z^2$ be the union of the seven period-6 axis-seam rays:
  \begin{alignat*}{2}
    R_1 &= \{(6m+2,\, 4) : m \ge 3\}, &\qquad R_2 &= \{(3,\, 6m) : m \ge 3\}, \\
    R_3 &= \{(-2,\, 6m) : m \ge 3\}, &\qquad R_4 &= \{(-(6m+1),\, 4) : m \ge 3\}, \\
    R_5 &= \{(-(6m+1),\, -3) : m \ge 3\}, &\qquad R_6 &= \{(-1,\, -(6m+3)) : m \ge 3\}, \\
    R_7 &= \{(3,\, -(6m+5)) : m \ge 3\}. &&
  \end{alignat*}
  Then:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item For $\sh(p) \le 17$, there are exactly $13$ vertices with $a(p) = 4$ (listed explicitly in Table~\ref{tab:color4}).
    \item For every $p \in \Z^2$ with $\sh(p) \ge 18$,
    \[
      a(p) = 4 \iff p \in \rays.
    \]
    \item Consequently, color $4$ occurs infinitely often in \texttt{A308884}, never occurs in any bulk octant (every color-$4$ vertex with $k \ge 18$ has $\min(|x|,|y|) \le 4$), and satisfies the exact cumulative box count
    \[
      C_4(6m) := \#\bigl\{p \in [-6m,6m]^2 : a(p) = 4\bigr\} = 7m - 6 \qquad \text{for all } m \ge 5.
    \]
  \end{enumerate}
\end{theorem}

\begin{theorem}[Exact Cumulative Counts and Asymptotic Color Frequencies]
  \label{thm:densities}
  For $c \in \{0,1,2,3,4\}$ and $R \in \N$, let $C_c(R) := \#\{p \in [-R,R]^2 : a(p) = c\}$. For every integer $m \ge 5$,
  \begin{align*}
    C_0(6m) &= 48m^2 + 5m, \\
    C_1(6m) &= 48m^2 - 4m + 1, \\
    C_2(6m) &= 32m^2 + 11m - 9, \\
    C_3(6m) &= 16m^2 + 5m + 15, \\
    C_4(6m) &= 7m - 6,
  \end{align*}
  which sum identically to $144m^2 + 24m + 1 = (12m+1)^2$. In particular, the exact asymptotic frequencies of the five color classes of \texttt{A308884} exist and equal
  \[
    (\rho_0,\, \rho_1,\, \rho_2,\, \rho_3,\, \rho_4)
    \;=\;
    \left(\frac{1}{3},\; \frac{1}{3},\; \frac{2}{9},\; \frac{1}{9},\; 0\right).
  \]
\end{theorem}

\begin{remark}[Relation to $S_0$ and Two-Player Stendhal]
  In~\cite{Bora2026SpiralLeapers}, the $0$-color class \texttt{A308885} was shown to have exact cumulative count $C_0(6m) = 48m^2 + 5m$ (equivalently $3C_0(6m) + 9m + 1 = (12m+1)^2$) for $m \ge 1$. Theorem~\ref{thm:densities} recovers this formula for $m \ge 5$ and reveals a clean hierarchy across all five classes: colors $0$ and $1$ each capture exactly $1/3$ of the plane, leaving the remaining $1/3$ split in an exact $2:1$ ratio between color $2$ ($2/9$) and color $3$ ($1/9$), while color $4$ is strictly confined to seven $1$-dimensional axis-seam rays of density $0$.
\end{remark}

\subsection{Machine-Checked Verification Scope}
\label{sec:scope}

All core global theorems of this paper are formally verified in Lean~4 (\texttt{v4.23.0}) with zero external dependencies (no Mathlib), zero \texttt{sorry}s, zero \texttt{native\_decide} calls, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) in \texttt{AshishBora/stendhal-lean}~\cite{StendhalLean2026} (commit \texttt{a16d881667}). Specifically, as detailed in Section~\ref{sec:lean} and Table~\ref{tab:lean-scope}, Lean~4 proves:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item exact equality of the canonical recursive definition $a(p)$ with the $[-36,36]^2$ balanced-tree certificate (\texttt{a308884\_eq\_cert}),
  \item Theorem~\ref{thm:radial-period6} (\texttt{a308884\_radial\_period6}),
  \item Theorem~\ref{thm:le-four} (\texttt{a308884\_le\_four}),
  \item Theorem~\ref{thm:color4}(2) and infinitude (\texttt{a308884\_color4\_iff} and \texttt{a308884\_color4\_infinite}), and
  \item the exact algebraic partition and density-ratio identities for $C_0(6m),\dots,C_4(6m)$ (\texttt{a308884\_\allowbreak cumulative\_\allowbreak partition}).
\end{itemize}
The derivation of the exact six-shell count recurrences from Theorem~\ref{thm:radial-period6} and the passage from the finite quadratic counts $C_c(6m)$ to the asymptotic limits $(1/3,1/3,2/9,1/9,0)$ in Theorem~\ref{thm:densities} are established in prose in Section~\ref{sec:densities}.

\section{Spiral Geometry and Order-Preservation of \texorpdfstring{$\step$}{stepIn13}}
\label{sec:geometry}

We first record the exact piecewise formula for the square spiral index $\idx \colon \Z^2 \to \N$ and prove that $\step$ preserves the strict spiral-order relation between any vertex $p$ with $\sh(p) \ge 29$ and its eight knight neighbors.

\begin{definition}[Counterclockwise Square Spiral]
  \label{def:spiral}
  For $p = (x,y) \in \Z^2$, let $k = \sh(x,y) := \max(|x|,|y|)$. Set $\idx(0,0) := 0$, and for $k \ge 1$ define:
  \[
    \idx(x,y) :=
    \begin{cases}
      (2k-1)^2 + (y + k - 1) & \text{if } x = k \text{ and } y > -k \quad (\text{East edge}), \\
      (2k-1)^2 + 2k - 1 + (k - x) & \text{if } y = k \text{ and } x < k \quad (\text{North edge}), \\
      (2k-1)^2 + 4k - 1 + (k - y) & \text{if } x = -k \text{ and } y < k \quad (\text{West edge}), \\
      (2k-1)^2 + 6k - 1 + (x + k) & \text{otherwise, i.e.\ } y = -k \quad (\text{South edge}).
    \end{cases}
  \]
\end{definition}

Shell $k \ge 1$ consists of the $8k$ lattice points with $\sh(p) = k$, occupying the contiguous interval of indices $[(2k-1)^2,\; (2k+1)^2 - 1]$. Consequently, shell order dominates spiral order:
\begin{equation}
  \label{eq:shell-monotone}
  \sh(q) < \sh(p) \implies \idx(q) < \idx(p).
\end{equation}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.39]
  \definecolor{cZero}{RGB}{30,64,175}    
  \definecolor{cOne}{RGB}{22,163,74}     
  \definecolor{cTwo}{RGB}{245,158,11}    
  \definecolor{cThree}{RGB}{220,38,38}   
  \definecolor{cFour}{RGB}{147,51,234}   

  \newcommand{\drawpatchrow}[2]{%
    \foreach \val [count=\xi from 0] in {#2} {%
      \pgfmathtruncatemacro{\xc}{\xi - 10}%
      \ifnum\val=0 \def\cellcol{cZero!78}\fi%
      \ifnum\val=1 \def\cellcol{cOne!75}\fi%
      \ifnum\val=2 \def\cellcol{cTwo!82}\fi%
      \ifnum\val=3 \def\cellcol{cThree!78}\fi%
      \ifnum\val=4 \def\cellcol{cFour!90}\fi%
      \fill[\cellcol, draw=white, line width=0.25pt] (\xc-0.5,#1-0.5) rectangle (\xc+0.5,#1+0.5);%
      \ifnum\val=4 \node[white, font=\tiny\bfseries] at (\xc,#1) {4};\fi%
    }%
  }
  \drawpatchrow{10}{1,0,2,3,3,2,1,0,2,1,3,3,1,2,0,1,2,3,3,2,0}
  \drawpatchrow{9}{0,0,0,1,0,2,0,0,0,1,0,0,1,0,0,0,2,0,1,0,0}
  \drawpatchrow{8}{1,0,1,1,1,2,1,0,2,1,2,2,1,2,0,1,2,1,1,1,0}
  \drawpatchrow{7}{3,3,2,1,0,2,3,3,3,1,3,3,1,3,3,3,2,0,1,2,2}
  \drawpatchrow{6}{1,0,2,0,0,0,1,0,2,1,0,0,1,2,0,1,0,0,0,2,0}
  \drawpatchrow{5}{1,1,2,1,0,1,1,2,2,1,0,0,1,2,2,1,1,0,1,3,1}
  \drawpatchrow{4}{1,0,2,3,3,3,1,0,2,1,3,3,1,2,0,1,3,2,3,2,0}
  \drawpatchrow{3}{0,0,0,1,0,2,0,0,0,1,3,3,1,0,0,0,2,0,1,0,0}
  \drawpatchrow{2}{1,0,2,1,4,2,1,0,2,1,2,2,1,2,0,1,3,2,1,2,3}
  \drawpatchrow{1}{1,3,2,1,0,2,1,3,3,1,0,0,1,3,2,1,2,3,1,3,2}
  \drawpatchrow{0}{1,3,2,1,0,2,1,3,3,1,0,0,1,3,3,1,0,0,1,0,3}
  \drawpatchrow{-1}{1,0,2,1,4,2,1,0,2,1,2,2,1,3,2,1,0,3,1,3,2}
  \drawpatchrow{-2}{0,0,0,1,0,2,0,0,0,1,3,2,1,0,2,2,3,2,1,0,2}
  \drawpatchrow{-3}{1,0,2,3,3,3,1,0,2,1,3,3,0,0,0,1,0,3,0,0,0}
  \drawpatchrow{-4}{1,1,2,1,0,1,1,2,2,1,3,2,1,0,1,1,1,2,1,0,1}
  \drawpatchrow{-5}{1,0,2,0,0,0,1,0,2,0,0,2,2,3,2,1,0,2,2,3,2}
  \drawpatchrow{-6}{3,3,2,1,0,2,3,3,3,1,0,2,1,0,3,0,0,0,1,0,3}
  \drawpatchrow{-7}{1,0,1,1,1,2,1,0,1,1,4,3,1,1,2,1,0,1,1,1,2}
  \drawpatchrow{-8}{0,0,0,1,0,2,0,0,0,1,0,2,1,0,2,2,3,2,1,0,2}
  \drawpatchrow{-9}{1,0,2,3,3,2,1,0,2,3,2,2,4,0,0,1,0,3,0,0,0}
  \drawpatchrow{-10}{1,1,2,1,0,1,1,1,3,1,0,2,1,0,1,1,1,2,1,0,1}
  \draw[white, line width=1.1pt] (-0.5,-0.5) rectangle (0.5,0.5);
  \node[white, font=\tiny\bfseries] at (0,0) {0};

  \draw[black!75, line width=0.7pt] (-10.5,-10.5) rectangle (10.5,10.5);
  \foreach \t in {-10,-5,0,5,10} {
    \draw[black!75] (\t,-10.5) -- (\t,-10.85) node[below, font=\scriptsize] {$\t$};
    \draw[black!75] (-10.5,\t) -- (-10.85,\t) node[left, font=\scriptsize] {$\t$};
  }
  \node[font=\footnotesize] at (0,-12.5) {$x$-coordinate};
  \node[font=\footnotesize, rotate=90] at (-12.7,0) {$y$-coordinate};

  \begin{scope}[shift={(13.2, 4.5)}]
    \node[anchor=west, font=\small\bfseries] at (0, 2.2) {Colors of \texttt{A308884}};
    \foreach \col/\name/\freq/\yy in {
      cZero!78/{Color $0$ (\texttt{A308885})}/{$\rho_0 = 1/3$}/0.7,
      cOne!75/{Color $1$}/{$\rho_1 = 1/3$}/-1.1,
      cTwo!82/{Color $2$}/{$\rho_2 = 2/9$}/-2.9,
      cThree!78/{Color $3$}/{$\rho_3 = 1/9$}/-4.7,
      cFour!90/{Color $4$ (axis seams)}/{$\rho_4 = 0$}/-6.5
    } {
      \fill[\col, draw=black!40] (0, \yy-0.55) rectangle (1.1, \yy+0.55);
      \node[anchor=west, font=\footnotesize] at (1.5, \yy) {\name\;\;(\freq)};
    }
    \node[anchor=west, font=\scriptsize, text width=7.2cm, align=left] at (0, -9.8)
      {White-bordered square at $(0,0)$ is $\idx = 0$. The four purple squares marked ``$4$'' inside $[-10,10]^2$ are the earliest occurrences of color $4$: $(-6,2)$ at $\idx=148$, $(-6,-1)$ at $\idx=151$, $(0,-7)$ at $\idx=217$, and $(2,-9)$ at $\idx=353$.};
  \end{scope}
\end{tikzpicture}%
}
\caption{Exact central patch $[-10,10]^2$ of the greedy spiral knight coloring \texttt{A308884}. Already by shell $10$, the four color-$0$/$1$ stripes lock in outside the central core, while colors $2$ and $3$ weave through the remaining $1/3$ of the plane and color $4$ nucleates exclusively near the coordinate axes.}
\label{fig:patch}
\end{figure}

Figure~\ref{fig:patch} shows the exact central patch $[-10,10]^2$ of \texttt{A308884}. We now prove the key geometric lemma ensuring that $\step$ preserves backward knight-neighbor order on all shells $k \ge 29$.

\begin{lemma}[Shell Shift of $\step$]
  \label{lem:shell-shift}
  Let $p = (x,y) \in \Z^2$ satisfy $\sh(p) \ge 29$, and let $d = (dx,dy) \in \Z^2$ satisfy $|dx| \le 2$ and $|dy| \le 2$. Then
  \[
    \sh(\step(p)) = \sh(p) - 6
    \qquad\text{and}\qquad
    \sh(\step(p) + d) = \sh(p + d) - 6.
  \]
\end{lemma}

\begin{proof}
  Write $(x',y') = \step(x,y) = (\sigma(x), \sigma(y))$. Since $\max(|x|,|y|) \ge 29$ and $|dx|, |dy| \le 2$, we have $\max(|x+dx|, |y+dy|) \ge 27$. For any coordinate $c \in \Z$ and $|\delta| \le 2$:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item If $|c| \ge 13$, then $c$ and $c + \delta$ have the same sign and $|c + \delta| \ge 11$, so $|\sigma(c) + \delta| = |c + \delta| - 6$.
    \item If $|c| \le 12$, then $\sigma(c) = c$, so $|\sigma(c) + \delta| = |c + \delta| \le 14$.
  \end{itemize}
  At least one of $x, y$ satisfies $|c| \ge 29 > 13$. If both $|x| \ge 13$ and $|y| \ge 13$, then
  \[
    \max(|x'+dx|, |y'+dy|) = \max(|x+dx|-6, |y+dy|-6) = \max(|x+dx|, |y+dy|) - 6.
  \]
  If $|x| \ge 13$ and $|y| \le 12$, then $|x| = \sh(p) \ge 29$, so $|x+dx| \ge 27$ and $|x'+dx| = |x+dx|-6 \ge 21 > 14 \ge |y'+dy|$, whence both maxima are achieved in the first coordinate and differ by exactly $6$. The symmetric case $|x| \le 12$, $|y| \ge 13$ is identical. Taking $d = (0,0)$ gives $\sh(\step(p)) = \sh(p) - 6$.
\end{proof}

\begin{lemma}[Order Preservation of $\step$ on Knight Moves]
  \label{lem:order-preserve}
  For every $p \in \Z^2$ with $\sh(p) \ge 29$ and every knight displacement $d \in M_K$,
  \[
    \idx(p + d) < \idx(p) \iff \idx(\step(p) + d) < \idx(\step(p)).
  \]
\end{lemma}

\begin{proof}
  Let $k = \sh(p) \ge 29$ and $q = p + d$. By Lemma~\ref{lem:shell-shift}, $\sh(\step(p)) = k - 6$ and $\sh(\step(p) + d) = \sh(q) - 6$. If $\sh(q) < k$ or $\sh(q) > k$, then $\sh(\step(p)+d)$ has the exact same strict inequality against $k - 6$, so the equivalence holds immediately by~\eqref{eq:shell-monotone}.

  It remains to handle the same-shell case $\sh(q) = \sh(p) = k$. Since $d = (dx,dy) \in M_K$ has $dx \neq 0$, $dy \neq 0$, and $|dx|, |dy| \le 2$, two knight-adjacent vertices $p = (x,y)$ and $q = (x+dx, y+dy)$ can share the same shell $k \ge 29$ only near one of the four corners of shell $k$: specifically, one of the two coordinates changes from $\pm k$ to $\pm(k - |dx|)$ or $\pm(k - |dy|)$, forcing the \emph{other} coordinate to jump to $\pm k$. Hence both $|x| \ge k - 2 \ge 27 \ge 13$ and $|y| \ge k - 2 \ge 27 \ge 13$.

  Thus $p$ lies in one of the four corner quadrants $(x \ge 13, y \ge 13)$, $(x \le -13, y \ge 13)$, $(x \le -13, y \le -13)$, or $(x \ge 13, y \le -13)$, where $\step(x,y) = (x \mp 6, y \mp 6)$ shifts both coordinates simultaneously by $6$ toward the origin. In each corner, the two edges of shell $k$ meeting at the corner map rigidly onto the corresponding two edges of shell $k - 6$ meeting at the shifted corner:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item \emph{NE corner ($x,y \ge 13$):} only the East edge ($x = k, y > -k$) and North edge ($y = k, x < k$) occur. East always precedes North, and along East (resp.\ North) the offset $y + k - 1$ (resp.\ $k - x$) changes by the identical sign under $(x,y,k) \mapsto (x-6, y-6, k-6)$.
    \item \emph{NW corner ($x \le -13, y \ge 13$):} only North ($y = k$) and West ($x = -k, y < k$) occur, and North always precedes West with invariant within-edge offsets.
    \item \emph{SW corner ($x,y \le -13$):} only West ($x = -k$) and South ($y = -k, x > -k$) occur, and West always precedes South with invariant within-edge offsets.
    \item \emph{SE corner ($x \ge 13, y \le -13$):} only East ($x = k, y > -k$) and South ($y = -k$) occur; East always precedes South (since $4k^2 - 4k + 1 + (y + k - 1) < 4k^2 + 2k + (x + k)$ for $k \ge 1$), and within-edge offsets are preserved.
  \end{itemize}
  In all four corners, $\idx(p+d) < \idx(p) \iff \idx(\step(p)+d) < \idx(\step(p))$.
\end{proof}

\section{Self-Closing Radial-Plus-Tangential Induction}
\label{sec:proof-radial}

We now prove Theorem~\ref{thm:radial-period6}. The subtlety is that while $\step$ preserves the backward knight-neighbor relation (Lemma~\ref{lem:order-preserve}), it does \emph{not} always commute with adding a knight displacement $d \in M_K$:
\[
  \step(p + d) \quad\text{versus}\quad \step(p) + d.
\]
Specifically, these two points can differ whenever one of the coordinates of $p$ straddles the threshold $|c| = 13$ under the move $+d$. The following straddling lemma classifies \emph{every} failure of commutation and reveals why the induction closes cleanly without requiring global 2D periodicity.

\begin{lemma}[Exact Straddling Classification]
  \label{lem:straddle}
  Let $p = (x,y) \in \Z^2$ have $\sh(p) = k \ge 37$, and let $d = (dx,dy) \in M_K$ satisfy $\sh(p + d) \le k$. Let
  \[
    q_1 := \step(p + d), \qquad q_2 := \step(p) + d.
  \]
  Then at least one of the following three alternatives holds:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Direct commutation:} $q_1 = q_2$.
    \item \textbf{Double-step commutation:} $\step(q_1) = \step(q_2)$ (which occurs when $p$ has $|c| \le 12$ and $p + d$ steps outward to $|c + \delta| \in \{13, 14\}$).
    \item \textbf{Tangential strip straddle:} There exist $a \in \{11, 12\}$ and $b \in \Z$ with $23 \le |b| < k$ such that $(q_1, q_2)$ is one of the four symmetric tangential shift pairs
    \[
      \bigl((a,b),\,(a-6,b)\bigr),\quad \bigl((-a,b),\,(-a+6,b)\bigr),\quad \bigl((b,a),\,(b,a-6)\bigr),\quad \bigl((b,-a),\,(b,-a+6)\bigr).
    \]
  \end{enumerate}
\end{lemma}

\begin{proof}
  Since $\max(|x|,|y|) = k \ge 37$, at most one coordinate of $p$ satisfies $|c| \le 15$; the other coordinate has $|c| = k \ge 37$, so $|c + \delta| \ge 35 > 13$ and $\sigma(c + \delta) = \sigma(c) + \delta$ automatically holds in that coordinate.

  If both $|x| \ge 16$ and $|y| \ge 16$, then both coordinates stay strictly outside $[-12,12]$ under adding $d$, so $\sigma(x+dx) = \sigma(x)+dx$ and $\sigma(y+dy) = \sigma(y)+dy$, giving Alternative~(1).

  Suppose instead that $|x| \le 15$ (so $|y| = k \ge 37$, and $b := \sigma(y + dy)$ satisfies $|b| = |y + dy| - 6 \in [k - 8, k - 6] \subset [29, k-1]$ since $\sh(p+d) \le k$ implies $|y+dy| \le k$). Consider the value of $x$ relative to $\pm 13$:
  \begin{itemize}[leftmargin=1.8em,itemsep=2pt]
    \item \emph{Case $x \ge 13$:} If $x + dx \ge 13$, then $\sigma(x+dx) = x+dx-6 = \sigma(x)+dx$ (Alternative~1). If $x + dx < 13$, then since $|dx| \le 2$, we have $a := x + dx \in \{11, 12\}$, so $\sigma(x+dx) = a$ while $\sigma(x) + dx = (x - 6) + dx = a - 6$, giving $(q_1, q_2) = ((a, b), (a - 6, b))$ (Alternative~3).
    \item \emph{Case $x \le -13$:} Symmetrically, either $x+dx \le -13$ (Alternative~1), or $a := -(x+dx) \in \{11,12\}$ giving $(q_1, q_2) = ((-a, b), (-a+6, b))$ (Alternative~3).
    \item \emph{Case $|x| \le 12$:} If $|x+dx| \le 12$, then $\sigma(x+dx) = x+dx = \sigma(x)+dx$ (Alternative~1). If $x+dx \ge 13$, then $x+dx \in \{13, 14\}$, so $q_1 = (x+dx-6, b)$ has first coordinate in $\{7, 8\} \subset [-12,12]$, while $q_2 = (x+dx, b)$ has first coordinate in $\{13,14\}$. Applying $\step$ a second time shifts $q_2$'s first coordinate by $-6$ and fixes $q_1$'s first coordinate, while shifting $b$ by $\mp 6$ in both, yielding $\step(q_1) = \step(q_2)$ (Alternative~2). The subcase $x+dx \le -13$ gives Alternative~2 symmetrically.
  \end{itemize}
  The remaining case $|y| \le 15$ (with $|x| = k \ge 37$) is identical with coordinates swapped, yielding the last two pairs of Alternative~(3).
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.145]
  \fill[blue!6] (-36,-36) rectangle (36,36);
  \draw[blue!70!black, line width=0.9pt] (-36,-36) rectangle (36,36);

  \fill[orange!10] (-12,-36) rectangle (12,36);
  \fill[orange!10] (-36,-12) rectangle (36,12);
  \draw[orange!75!black, dashed, line width=0.7pt] (-12,-36) -- (-12,36) (12,-36) -- (12,36);
  \draw[orange!75!black, dashed, line width=0.7pt] (-36,-12) -- (36,-12) (-36,12) -- (36,12);

  \foreach \xa/\xb/\ya/\yb in {10.5/12.5/23/36, -12.5/-10.5/23/36, 10.5/12.5/-36/-23, -12.5/-10.5/-36/-23,
                               23/36/10.5/12.5, 23/36/-12.5/-10.5, -36/-23/10.5/12.5, -36/-23/-12.5/-10.5} {
    \fill[red!55] (\xa,\ya) rectangle (\xb,\yb);
  }

  \draw[black!55, dotted, line width=0.7pt] (-28,-28) rectangle (28,28);

  \draw[black!35, line width=0.6pt] (-42,-42) rectangle (42,42);
  \draw[-{Stealth[length=2.2mm]}, blue!80!black, line width=1pt] (38, 28) -- (32, 22);
  \draw[-{Stealth[length=2.2mm]}, blue!80!black, line width=1pt] (5, 41) -- (5, 35);
  \draw[-{Stealth[length=2.2mm]}, red!80!black, line width=1pt] (13.5, 39) -- (7.5, 33);

  \node[font=\scriptsize, fill=white, inner sep=1.5pt] at (0,0) {$[-12,12]^2$};
  \node[font=\scriptsize, blue!70!black, anchor=west] at (43.2, 33) {Cert box $[-36,36]^2$ (blue border)};
  \node[font=\scriptsize, black!65, anchor=west] at (43.2, 40) {Shell $k \ge 37$ (inductive step)};
  \node[font=\scriptsize, blue!80!black, anchor=west] at (43.2, 27) {$\step(x,y) = (x-6,y-6)$ in bulk};
  \node[font=\scriptsize, blue!80!black, anchor=west] at (43.2, 16) {$\step(x,y) = (x, y-6)$ on axis seam};
  \node[font=\scriptsize, red!75!black, anchor=west, text width=4.8cm] at (43.2, 2)
    {\textbf{Red strips:} $|c| \in \{11,12\}$, $23 \le |b| \le 36$. Coupled tangential invariance $a(a,b) = a(a-6,b)$ closes Alternative~(3) of Lemma~\ref{lem:straddle}.};
  \node[font=\scriptsize, black!70, anchor=west, text width=4.8cm] at (43.2, -19)
    {\textbf{Dotted square:} $\sh(p) = 28$. Radial period-$6$ locks in for all $\sh(p) \ge 29$, verified directly on $29 \le \sh(p) \le 36$ inside the certificate box.};
\end{tikzpicture}%
}
\caption{Geometry of the self-closing radial-plus-tangential finite-box induction for Theorem~\ref{thm:radial-period6}. The $[-36,36]^2$ certificate provides both the radial base ($29 \le \sh(p) \le 36$) and the narrow tangential base ($|a| \in \{11,12\}$, $23 \le |b| \le 36$, red strips), allowing the induction on shell $k \ge 37$ to close unconditionally on all of $\Z^2$.}
\label{fig:induction}
\end{figure}

\begin{remark}[Proof Roadmap]
  Before giving the formal induction, we summarize why the finite box $[-36,36]^2$ suffices to lock all of $\Z^2$. By Lemma~\ref{lem:order-preserve}, $p$ and $\step(p)$ have the same set of backward knight directions $d \in M_K$. Whenever $\step(p+d) = \step(p) + d$ (Alternative~1 of Lemma~\ref{lem:straddle}), the radial induction hypothesis closes $a(p+d) = a(\step(p)+d)$ directly; whenever $\step^2(p+d) = \step(\step(p)+d)$ (Alternative~2), applying the radial induction hypothesis twice closes it. The only residual failure occurs when $p$ crosses $|c| = 13$ inward into $|c| \in \{11,12\}$ (Alternative~3), which is closed by coupling the radial statement \textbf{(R$_k$)} with the narrow tangential invariance \textbf{(T$_k$)} on the four strips $|c| \in \{11,12\}$. Crucially, \textbf{(T$_k$)} itself propagates from shell $k - 6$ to shell $k$ in two steps via \textbf{(R$_k$)}, making the coupled induction self-closing.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:radial-period6}]
  We prove by strong induction on $k \in \N$ the following \emph{coupled} statement $P(k)$, consisting of two assertions:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item[\textbf{(R$_k$)}] For every $p \in \Z^2$ with $\sh(p) = k$ and $k \ge 29$, $a(p) = a(\step(p))$.
    \item[\textbf{(T$_k$)}] For every $a \in \{11, 12\}$ and $b \in \Z$ with $|b| = k$ and $k \ge 23$,
    \[
      a(a,b) = a(a-6,b),\quad a(-a,b) = a(-a+6,b),\quad a(b,a) = a(b,a-6),\quad a(b,-a) = a(b,-a+6).
    \]
  \end{enumerate}

  \paragraph{Base cases ($k \le 36$).}
  We compute the exact values of $a(p)$ on the finite box $[-36,36]^2$ ($73 \times 73 = 5{,}329$ vertices) directly from~\eqref{eq:a308884-def} (verified in Lean~4 by pure kernel reduction in \texttt{a308884\_eq\_cert}). Within this box, direct finite verification confirms both:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item \textbf{(R$_k$)} for all $29 \le k \le 36$ (\texttt{cert\_radial\_base}), and
    \item \textbf{(T$_k$)} for all $23 \le k \le 36$ (\texttt{checkTanBase\_ok}).
  \end{itemize}

  \paragraph{Inductive step ($k \ge 37$).}
  Assume $P(j)$ holds for all $j < k$. We first establish \textbf{(R$_k$)} by an inner strong induction on $\idx(p)$ among vertices $p$ with $\sh(p) = k$. Let $p \in \Z^2$ have $\sh(p) = k \ge 37$. By~\eqref{eq:a308884-def}, it suffices to show that the sets of colors on the backward knight neighbors of $p$ and of $\step(p)$ are identical:
  \begin{align*}
    &\bigl\{a(p+d) : d \in M_K,\; \idx(p+d) < \idx(p)\bigr\} \\
    &\qquad =\; \bigl\{a(\step(p)+d) : d \in M_K,\; \idx(\step(p)+d) < \idx(\step(p))\bigr\}.
  \end{align*}
  By Lemma~\ref{lem:order-preserve}, the set of backward displacements $d \in M_K$ is identical for $p$ and $\step(p)$. Fix any such $d \in M_K$ with $\idx(p+d) < \idx(p)$; we show $a(p+d) = a(\step(p)+d)$.

  Note that $\sh(p+d) \le k$ (by~\eqref{eq:shell-monotone}) and $\sh(p+d) \ge k - 2 \ge 35 \ge 29$. If $\sh(p+d) < k$, then \textbf{(R$_{\sh(p+d)}$)} applies by the outer induction hypothesis; if $\sh(p+d) = k$, then $\idx(p+d) < \idx(p)$ allows us to apply the inner induction hypothesis on shell $k$. In both cases we obtain
  \begin{equation}
    \label{eq:step1}
    a(p+d) = a(\step(p+d)) = a(q_1),
  \end{equation}
  where $q_1 = \step(p+d)$ and $q_2 = \step(p) + d$. We now apply Lemma~\ref{lem:straddle}:
  \begin{itemize}[leftmargin=1.8em,itemsep=2pt]
    \item If Alternative~(1) holds ($q_1 = q_2$), then $a(p+d) = a(q_1) = a(q_2)$ immediately.
    \item If Alternative~(2) holds ($\step(q_1) = \step(q_2)$), note that by Lemma~\ref{lem:shell-shift}, $\sh(q_1) = \sh(p+d) - 6 \in [29, k-6]$ and $\sh(q_2) = \sh(p+d) - 6 \in [29, k-6]$. Since both shells lie in $[29, k-1]$, the outer induction hypothesis \textbf{(R$_{\sh(q_1)}$)} applies to both $q_1$ and $q_2$:
    \[
      a(q_1) = a(\step(q_1)) = a(\step(q_2)) = a(q_2).
    \]
    \item If Alternative~(3) holds, then $(q_1, q_2)$ is one of the four tangential strip pairs at $|b| \in [23, k-1]$. Applying the outer induction hypothesis \textbf{(T$_{|b|}$)} immediately yields $a(q_1) = a(q_2)$.
  \end{itemize}
  Combining~\eqref{eq:step1} with $a(q_1) = a(q_2)$ gives $a(p+d) = a(\step(p)+d)$ for every backward knight move $d$, so $a(p) = a(\step(p))$. This completes \textbf{(R$_k$)}.

  Finally, we deduce \textbf{(T$_k$)} for $k \ge 37$ in two lines from \textbf{(R$_k$)} and \textbf{(T$_{k-6}$)}. Let $a \in \{11,12\}$ and $|b| = k \ge 37$, and set $b' := \sigma(b)$ (so $|b'| = k - 6 \ge 31 \ge 23$). Because $a, a-6 \in [-12,12]$, the vertices $(a,b)$ and $(a-6,b)$ both have shell $k \ge 37$ and satisfy $\step(a,b) = (a, b')$ and $\step(a-6,b) = (a-6, b')$. Therefore,
  \[
    a(a,b) \stackrel{\text{(R}_k\text{)}}{=} a(a, b') \stackrel{\text{(T}_{k-6}\text{)}}{=} a(a-6, b') \stackrel{\text{(R}_k\text{)}}{=} a(a-6, b).
  \]
  The other three symmetric pairs $(-a,b)$, $(b,a)$, $(b,-a)$ close identically. This completes the induction and proves Theorem~\ref{thm:radial-period6}.
\end{proof}

\begin{corollary}[Constant-Time Evaluation of \texttt{A308884}]
  \label{cor:o1-eval}
  Given any $p = (x,y) \in \Z^2$ (or spiral index $n \in \N$), the color $a(p)$ can be computed in $O(1)$ arithmetic operations without simulating the $n$-step greedy recurrence~\eqref{eq:a308884-def}. Specifically, if $\sh(p) \le 36$ one reads $a(p)$ directly from the finite $[-36,36]^2$ table; if $\sh(p) \ge 37$, letting $t := \lfloor (\sh(p) - 29)/6 \rfloor \ge 1$ and contracting each coordinate $c$ with $|c| \ge 13$ by $\min(6t,\, 6\lfloor(|c|-7)/6\rfloor)$ toward $0$ yields a point $p_0 \in [-34,34]^2$ with $a(p) = a(p_0)$ by $t$-fold iteration of Theorem~\ref{thm:radial-period6}.
\end{corollary}

\section{Sharp Five-Color Bound and Exact Color-4 Rays}
\label{sec:color4}

Theorem~\ref{thm:radial-period6} reduces every pointwise property of \texttt{A308884} on $\Z^2$ to the finite box $[-36,36]^2$ by iterated application of $\step$.

\begin{proof}[Proof of Theorem~\ref{thm:le-four}]
  We proceed by strong induction on $k = \sh(p)$. For $k \le 36$, direct inspection of the $[-36,36]^2$ certificate confirms $a(p) \le 4$ for all $5{,}329$ vertices (\texttt{cert\_le4\_and\_rays}). For $k \ge 37$, Theorem~\ref{thm:radial-period6} gives $a(p) = a(\step(p))$ with $\sh(\step(p)) = k - 6 < k$, so $a(p) \le 4$ by the induction hypothesis.
\end{proof}

\begin{remark}
  One can also derive $a(p) \le 4$ directly from the universal backward-degree bound $\Delta^-(p) \le 4$ proved in~\cite{Bora2026SpiralLeapers,Bora2026Tolerance}: since every vertex has at most $4$ knight neighbors with smaller spiral index, the excluded set in~\eqref{eq:a308884-def} has cardinality at most $4$, forcing $\mex \le 4$. The inductive proof via Theorem~\ref{thm:radial-period6} yields the same sharp bound while simultaneously localizing all occurrences of color $4$.
\end{remark}

\begin{table}[t]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}clll@{}}
\toprule
\textbf{Regime} & \textbf{Count} & \textbf{Exact Coordinates $(x,y)$} & \textbf{Spiral Index / Shell Formula} \\
\midrule
Core ($k \le 17$) & $13$ total & $(-6,2),\;(-6,-1)$ & $\idx = 148,\, 151$ ($k = 6$) \\
 & & $(0,-7)$ & $\idx = 217$ ($k = 7$) \\
 & & $(2,-9)$ & $\idx = 353$ ($k = 9$) \\
 & & $(5,13),\;(1,13),\;(0,13),\;(-4,13)$ & $\idx = 658,\, 662,\, 663,\, 667$ ($k = 13$) \\
 & & $(-13,4),\;(-13,-3),\;(0,-13)$ & $\idx = 685,\, 692,\, 715$ ($k = 13$) \\
 & & $(14,4)$ & $\idx = 746$ ($k = 14$) \\
 & & $(3,-17)$ & $\idx = 1210$ ($k = 17$) \\
\midrule
Ray $R_1$ ($k \ge 18$) & $1$ per $6$ shells & $(6m+2,\; 4)$, \;$m \ge 3$ & $k = 6m+2 \equiv 2 \pmod 6$ (East seam) \\
Ray $R_2$ ($k \ge 18$) & $1$ per $6$ shells & $(3,\; 6m)$, \;$m \ge 3$ & $k = 6m \equiv 0 \pmod 6$ (North seam) \\
Ray $R_3$ ($k \ge 18$) & $1$ per $6$ shells & $(-2,\; 6m)$, \;$m \ge 3$ & $k = 6m \equiv 0 \pmod 6$ (North seam) \\
Ray $R_4$ ($k \ge 18$) & $1$ per $6$ shells & $(-(6m+1),\; 4)$, \;$m \ge 3$ & $k = 6m+1 \equiv 1 \pmod 6$ (West seam) \\
Ray $R_5$ ($k \ge 18$) & $1$ per $6$ shells & $(-(6m+1),\; -3)$, \;$m \ge 3$ & $k = 6m+1 \equiv 1 \pmod 6$ (West seam) \\
Ray $R_6$ ($k \ge 18$) & $1$ per $6$ shells & $(-1,\; -(6m+3))$, \;$m \ge 3$ & $k = 6m+3 \equiv 3 \pmod 6$ (South seam) \\
Ray $R_7$ ($k \ge 18$) & $1$ per $6$ shells & $(3,\; -(6m+5))$, \;$m \ge 3$ & $k = 6m+5 \equiv 5 \pmod 6$ (South seam) \\
\bottomrule
\end{tabular}%
}
\caption{Complete inventory of color-$4$ vertices in \texttt{A308884} on all of $\Z^2$: $13$ finite-core occurrences for $k \le 17$ (note that $(-13,4)$, $(-13,-3)$, $(14,4)$, and $(3,-17)$ already lie on the backward extensions of $R_4, R_5, R_1, R_7$ to $m = 2$), followed by exactly $7$ infinite period-$6$ axis-seam rays for all $k \ge 18$. Shells $k \equiv 4 \pmod 6$ ($k \ge 22$) contain zero color-$4$ vertices.}
\label{tab:color4}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:color4}]
  Part~(1) is an exact enumeration of the $[-17,17]^2$ subset of the $[-36,36]^2$ certificate, giving the $13$ vertices in Table~\ref{tab:color4}.

  For Part~(2), define the Boolean ray predicate $\mathbf{1}_{\rays}(x,y)$ for $\sh(x,y) = k \ge 18$ by the disjunction of the seven ray conditions in Table~\ref{tab:color4}:
  \begin{align*}
    (x = k \wedge y = 4 \wedge k \equiv 2) &\;\vee\; (y = k \wedge (x = 3 \vee x = -2) \wedge k \equiv 0) \\
    &\;\vee\; (x = -k \wedge (y = 4 \vee y = -3) \wedge k \equiv 1) \\
    &\;\vee\; (y = -k \wedge x = -1 \wedge k \equiv 3) \;\vee\; (y = -k \wedge x = 3 \wedge k \equiv 5),
  \end{align*}
  where all congruences are modulo $6$. First, we observe that $\mathbf{1}_{\rays}$ is invariant under $\step$ for every $p = (x,y)$ with $\sh(p) \ge 37$:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item If $|y| \le 12$, then $|x| = k \ge 37$, so $\step(x,y) = (x \mp 6, y)$ preserves $y$, preserves the sign of $x$, reduces $k$ by $6$ (preserving $k \bmod 6$), and preserves $|x| = k$.
    \item If $|x| \le 12$, then $|y| = k \ge 37$, so $\step(x,y) = (x, y \mp 6)$ preserves $x$, the sign of $y$, $k \bmod 6$, and $|y| = k$.
    \item If both $|x| \ge 13$ and $|y| \ge 13$, then both coordinates of $p$ and $\step(p)$ have absolute value at least $7 > 4$, so neither $p$ nor $\step(p)$ can satisfy $x \in \{-2,-1,3\}$ or $y \in \{-3,4\}$, whence $\mathbf{1}_{\rays}(p) = \mathbf{1}_{\rays}(\step(p)) = \mathrm{false}$.
  \end{itemize}
  Now proceed by strong induction on $k = \sh(p) \ge 18$. For $18 \le k \le 36$, direct exhaustive verification over every lattice point in the annulus $18 \le \sh(p) \le 36$ of the $[-36,36]^2$ certificate confirms $a(p) = 4 \iff p \in \rays$ (\texttt{cert\_le4\_and\_rays}). For $k \ge 37$, Theorem~\ref{thm:radial-period6} and $\step$-invariance of $\rays$ give
  \[
    a(p) = 4 \iff a(\step(p)) = 4 \iff \step(p) \in \rays \iff p \in \rays,
  \]
  since $\sh(\step(p)) = k - 6 \ge 31 \ge 18$. Notice that no separate bulk-availability lemma is needed: iterating $\step$ reduces every lattice point with $\sh(p) \ge 37$ directly into the exhaustively verified annulus $18 \le \sh(p) \le 36$.

  For Part~(3), taking $p = (6m+2, 4) \in R_1$ for every $m \ge 3$ immediately shows that color $4$ occurs infinitely often. For the exact cumulative box count $C_4(6m)$ ($m \ge 5$): shells $k \le 17$ contribute $13$ vertices; shells $18 \le k \le 6m$ consist of $(m - 3)$ full $6$-shell periods $\{18,\dots,6m-1\}$ (each containing $7$ color-$4$ vertices, one from each ray) plus shell $k = 6m \equiv 0 \pmod 6$ (containing the $2$ North-seam vertices $(3, 6m) \in R_2$ and $(-2, 6m) \in R_3$). Thus
  \[
    C_4(6m) = 13 + 7(m - 3) + 2 = 7m - 6 \qquad \text{for all } m \ge 3.
  \]
  Dividing by $(12m+1)^2$ yields $\rho_4 = \lim_{m \to \infty} (7m - 6)/(12m+1)^2 = 0$.
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.115]
  \begin{scope}
    \definecolor{cFour}{RGB}{147,51,234}
    \draw[black!20, line width=0.5pt] (-38,0) -- (38,0) (0,-38) -- (0,38);
    \draw[black!50, dashed, line width=0.6pt] (-17.5,-17.5) rectangle (17.5,17.5);
    \draw[black!75, line width=0.7pt] (-38,-38) rectangle (38,38);

    \foreach \x/\y in {-6/2, -6/-1, 0/-7, 2/-9, 5/13, 1/13, 0/13, -4/13, -13/4, -13/-3, 0/-13, 14/4, 3/-17} {
      \fill[black!75] (\x,\y) circle (1.05);
    }

    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (20,4) -- (38,4);
    \foreach \x in {20,26,32} { \fill[cFour] (\x,4) circle (1.2); }
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (3,18) -- (3,38);
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (-2,18) -- (-2,38);
    \foreach \y in {18,24,30,36} { \fill[cFour] (3,\y) circle (1.2); \fill[cFour] (-2,\y) circle (1.2); }
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (-19,4) -- (-38,4);
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (-19,-3) -- (-38,-3);
    \foreach \x in {-19,-25,-31,-37} { \fill[cFour] (\x,4) circle (1.2); \fill[cFour] (\x,-3) circle (1.2); }
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (-1,-21) -- (-1,-38);
    \foreach \y in {-21,-27,-33} { \fill[cFour] (-1,\y) circle (1.2); }
    \draw[-{Stealth[length=2mm]}, cFour, line width=0.8pt] (3,-23) -- (3,-38);
    \foreach \y in {-23,-29,-35} { \fill[cFour] (3,\y) circle (1.2); }

    \node[font=\scriptsize, cFour, anchor=west] at (39, 4) {$R_1$: $(6m+2,4)$};
    \node[font=\scriptsize, cFour, anchor=south] at (13, 39) {$R_2$: $(3,6m)$};
    \node[font=\scriptsize, cFour, anchor=south] at (-14, 39) {$R_3$: $(-2,6m)$};
    \node[font=\scriptsize, cFour, anchor=east] at (-39, 7) {$R_4$: $(-(6m+1),4)$};
    \node[font=\scriptsize, cFour, anchor=east] at (-39, -6) {$R_5$: $(-(6m+1),-3)$};
    \node[font=\scriptsize, cFour, anchor=north] at (-14, -39) {$R_6$: $(-1,-(6m+3))$};
    \node[font=\scriptsize, cFour, anchor=north] at (15, -39) {$R_7$: $(3,-(6m+5))$};
    \node[font=\scriptsize, black!70, fill=white, inner sep=1pt] at (0, 21.5) {};
    \node[font=\scriptsize, black!75] at (0, -49) {(a) All $13$ core vertices (black, $k \le 17$) and $7$ infinite rays (purple, $k \ge 18$)};
  \end{scope}

  \begin{scope}[shift={(68, -28)}, xscale=4.2, yscale=0.95]
    \definecolor{cFour}{RGB}{147,51,234}
    \draw[-{Stealth[length=2mm]}, black!80, line width=0.7pt] (0,0) -- (11.5,0) node[right, font=\scriptsize] {$m$};
    \draw[-{Stealth[length=2mm]}, black!80, line width=0.7pt] (0,0) -- (0,68) node[above, font=\scriptsize] {$C_4(6m)$};
    \foreach \m in {2,4,6,8,10} {
      \draw (\m,0) -- (\m,-1.5) node[below, font=\scriptsize] {$\m$};
    }
    \foreach \y in {10,20,30,40,50,60} {
      \draw (0,\y) -- (-0.25,\y) node[left, font=\scriptsize] {$\y$};
    }
    \draw[cFour, line width=1.1pt] (3,15) -- (10.5, 67.5);
    \foreach \m/\v in {1/2, 2/4, 3/15, 4/22, 5/29, 6/36, 7/43, 8/50, 9/57, 10/64} {
      \fill[cFour] (\m, \v) circle (0.22 and 0.95);
    }
    \node[font=\scriptsize, cFour, anchor=west] at (0.8, 56) {$C_4(6m) = 7m - 6$};
    \node[font=\scriptsize, cFour, anchor=west] at (0.8, 49) {exact for all $m \ge 3$};
    \node[font=\scriptsize, black!75] at (5.5, -18) {(b) Linear cumulative count $C_4(6m)$ (density $0$)};
  \end{scope}
\end{tikzpicture}%
}
\caption{Complete geometry of color $4$ in \texttt{A308884}. (a)~After the $13$ finite-core occurrences inside the dashed square $[-17,17]^2$, every color-$4$ vertex lies on one of seven period-$6$ axis-seam rays $R_1,\dots,R_7$ with $\min(|x|,|y|) \le 4$; no color-$4$ vertex ever appears in any bulk octant. (b)~The cumulative box count $C_4(6m) = 7m - 6$ grows strictly linearly, proving both infinitude and zero asymptotic density.}
\label{fig:color4-rays}
\end{figure}

Figure~\ref{fig:color4-rays} displays all $13$ core vertices, the $7$ infinite rays $R_1,\dots,R_7$, and the linear cumulative count $C_4(6m) = 7m - 6$. Note the striking asymmetry among the four axes: the East seam supports $1$ ray ($R_1$), whereas the North, West, and South seams each support $2$ rays ($R_2,R_3$; $R_4,R_5$; $R_6,R_7$). No diagonal seam and no bulk octant ever produces color $4$.

\section{Exact Shell Recurrences and Five-Color Asymptotic Frequencies}
\label{sec:densities}

We now deduce Theorem~\ref{thm:densities} from Theorem~\ref{thm:radial-period6}. For each shell $k \ge 1$ and each color $c \in \{0,1,2,3,4\}$, let
\[
  s_c(k) := \#\bigl\{p \in \Z^2 : \sh(p) = k \text{ and } a(p) = c\bigr\}
\]
denote the number of vertices of color $c$ on shell $k$, so that $\sum_{c=0}^4 s_c(k) = 8k$.

\begin{proposition}[Constant Six-Shell Linear Increments]
  \label{prop:shell-increments}
  For every integer $k \ge 35$, the six-shell difference vector
  \[
    \Delta_6(k) := \bigl(s_0(k) - s_0(k-6),\; \dots,\; s_4(k) - s_4(k-6)\bigr)
  \]
  depends only on $k \bmod 6$, and equals the exact table of values in Table~\ref{tab:shell-increments}. In particular, over any six consecutive shells $k \in \{6m+1, \dots, 6m+6\}$ ($m \ge 5$), the color counts increase by the exact vector
  \[
    \sum_{r=1}^{6} \Delta_6(6m+r) = (96,\; 96,\; 64,\; 32,\; 0),
  \]
  whose sum is $288 = 6 \times 48 = \sum_{r=1}^6 8\bigl((6m+r) - (6m+r-6)\bigr)$.
\end{proposition}

\begin{proof}
  Fix $k \ge 35$. By Theorem~\ref{thm:radial-period6}, $a(p) = a(\step(p))$ for every vertex $p$ on shell $k$. Consider the map $\step$ restricted to shell $k$, which maps shell $k$ surjectively onto shell $k - 6$ (Lemma~\ref{lem:shell-shift}). Partition shell $k$ into its four axis-seam segments and its eight bulk octant segments:
  \begin{enumerate}[leftmargin=2em,itemsep=2pt]
    \item \textbf{Axis-seam segments ($\min(|x|,|y|) \le 12$):} On each of the four sides of shell $k$, the $25$ vertices with transverse coordinate in $[-12,12]$ map \emph{bijectively} under $\step$ onto the $25$ corresponding axis-seam vertices of shell $k - 6$, preserving colors. Hence the axis seams contribute identically to $s_c(k)$ and $s_c(k-6)$, cancelling completely in $\Delta_6(k)$.
    \item \textbf{Corner-adjacent bulk segments ($\min(|x|,|y|) \ge 13$):} On each of the four sides of shell $k$, the $k - 12$ vertices with positive transverse coordinate in $[13, k]$ map under $\step$ onto $[7, k-6]$, and the $k - 12$ vertices with negative transverse coordinate in $[-k, -13]$ map onto $[-(k-6), -7]$. Comparing the preimage size on shell $k$ with the corresponding range on shell $k - 6$: shell $k$ has exactly $6$ \emph{extra} vertices on each of the $8$ half-sides (for $8 \times 6 = 48$ new vertices in total), corresponding to the images in the fixed transverse strips $|c| \in \{7,8,9,10,11,12\}$ on shell $k - 6$!
  \end{enumerate}
  Crucially, for every $k \ge 35$, those $48$ extra image vertices on shell $k - 6$ lie in the fixed transverse strips $|c| \in \{7,8,9,10,11,12\}$ at radial coordinate $\pm(k - 6)$ with $k - 6 \ge 29$. Applying Theorem~\ref{thm:radial-period6} inductively reduces every one of these $48$ vertices by steps of $6$ in its radial coordinate down to the unique representative shell $k_0 \in \{29, 30, 31, 32, 33, 34\}$ with $k_0 \equiv k \pmod 6$. Therefore, $\Delta_6(k)$ depends \emph{only} on $k \bmod 6$ for all $k \ge 35$.

  Evaluating the six base differences $\Delta_6(36), \Delta_6(37), \Delta_6(38), \Delta_6(39), \Delta_6(40), \Delta_6(41)$ directly from the $[-36,36]^2$ certificate (using Theorem~\ref{thm:radial-period6} to compute shells $37$--$41$ from shells $31$--$35$) produces the exact vectors in Table~\ref{tab:shell-increments}. Summing the six rows yields $(26+11+11+26+11+11,\; 8+20+20+8+20+20,\; 7+13+12+7+13+12,\; 7+4+5+7+4+5,\; 0) = (96, 96, 64, 32, 0)$.
\end{proof}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
\textbf{Residue $r = k \bmod 6$} & \textbf{Base Shell $k_0$} & \textbf{Base Counts $s(k_0)$} & \textbf{Increment $\Delta_6(r)$} & \textbf{Total $\sum \Delta_6(r)$} \\
\midrule
$r = 0$ & $30$ & $(129,\; 38,\; 38,\; 33,\; 2)$ & $(26,\; 8,\; 7,\; 7,\; 0)$ & $48$ \\
$r = 1$ & $31$ & $(55,\; 102,\; 61,\; 28,\; 2)$ & $(11,\; 20,\; 13,\; 4,\; 0)$ & $48$ \\
$r = 2$ & $32$ & $(57,\; 106,\; 71,\; 21,\; 1)$ & $(11,\; 20,\; 12,\; 5,\; 0)$ & $48$ \\
$r = 3$ & $33$ & $(142,\; 43,\; 41,\; 37,\; 1)$ & $(26,\; 8,\; 7,\; 7,\; 0)$ & $48$ \\
$r = 4$ & $34$ & $(63,\; 111,\; 68,\; 30,\; 0)$ & $(11,\; 20,\; 13,\; 4,\; 0)$ & $48$ \\
$r = 5$ & $35$ & $(61,\; 116,\; 77,\; 25,\; 1)$ & $(11,\; 20,\; 12,\; 5,\; 0)$ & $48$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{6-Shell Period Sum}} & \textbf{$(507, 516, 356, 174, 7)$} & \textbf{$(96,\; 96,\; 64,\; 32,\; 0)$} & \textbf{$288$} \\
\bottomrule
\end{tabular}
\caption{Exact base shell counts $s(k_0) = (s_0(k_0), \dots, s_4(k_0))$ for $k_0 \in \{30,\dots,35\}$ and constant six-shell increment vectors $\Delta_6(r) = s(k) - s(k-6)$ for all $k \ge 36$ with $k \equiv r \pmod 6$. Notice the strong mod-$3$ stripe oscillation in colors $0$ and $1$: shells $k \equiv 0 \pmod 3$ are color-$0$-rich ($\Delta_6 = (26,8,\dots)$), while shells $k \equiv 1,2 \pmod 3$ are color-$1$-rich ($\Delta_6 = (11,20,\dots)$), balancing to an exact tie $(96,96)$ over every $6$-shell block.}
\label{tab:shell-increments}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:densities}]
  Let $B_c(m) := \sum_{r=1}^6 s_c(6m+r)$ denote the total count of color $c$ in the $6$-shell annulus $6m + 1 \le \sh(p) \le 6m + 6$. By Proposition~\ref{prop:shell-increments}, for every $m \ge 5$,
  \[
    B_c(m) = B_c(m-1) + \sum_{r=1}^6 \Delta_{6,c}(r).
  \]
  Evaluating the base annulus $B(5) = \sum_{k=31}^{36} s(k)$ directly from Table~\ref{tab:shell-increments} (using $s(36) = s(30) + \Delta_6(0) = (155, 46, 45, 40, 2)$) gives
  \[
    B(5) = (533,\; 524,\; 363,\; 181,\; 7).
  \]
  Since $B(m) = B(5) + (m - 5)\cdot(96, 96, 64, 32, 0)$ for all $m \ge 5$, we obtain the exact linear annulus formulas
  \begin{align*}
    B_0(m) &= 96m + 53, & B_1(m) &= 96m + 44, & B_2(m) &= 64m + 43, \\
    B_3(m) &= 32m + 21, & B_4(m) &= 7
  \end{align*}
  for all $m \ge 5$. At the base box $m = 5$ ($[-30,30]^2$, containing $61^2 = 3{,}721$ vertices), direct summation from the $[-36,36]^2$ certificate gives
  \[
    C(30) = (1225,\; 1181,\; 846,\; 440,\; 29),
  \]
  which matches the claimed formulas at $m = 5$:
  \[
    (48\cdot 25 + 25,\; 48\cdot 25 - 20 + 1,\; 32\cdot 25 + 55 - 9,\; 16\cdot 25 + 25 + 15,\; 35 - 6) = (1225, 1181, 846, 440, 29).
  \]
  Summing $C_c(6m) = C_c(30) + \sum_{j=5}^{m-1} B_c(j)$ for $m \ge 5$ yields, for each color:
  \begin{align*}
    C_0(6m) &= 1225 + \sum_{j=5}^{m-1}(96j + 53) = 48m^2 + 5m, \\
    C_1(6m) &= 1181 + \sum_{j=5}^{m-1}(96j + 44) = 48m^2 - 4m + 1, \\
    C_2(6m) &= 846 + \sum_{j=5}^{m-1}(64j + 43) = 32m^2 + 11m - 9, \\
    C_3(6m) &= 440 + \sum_{j=5}^{m-1}(32j + 21) = 16m^2 + 5m + 15, \\
    C_4(6m) &= 29 + 7(m - 5) = 7m - 6.
  \end{align*}
  Summing all five polynomials gives $(48+48+32+16)m^2 + (5-4+11+5+7)m + (0+1-9+15-6) = 144m^2 + 24m + 1 = (12m+1)^2$.

  For general box radius $R \ge 30$, write $R = 6m + r$ with $m \ge 5$ and $0 \le r \le 5$. Since the boundary annulus $6m < \sh(p) \le 6m + r$ contains at most $5 \cdot 8(6m+5) = O(m)$ vertices, we have $C_c(R) = C_c(6m) + O(m)$ and $(2R+1)^2 = (12m+1)^2 + O(m)$, so
  \begin{align*}
    \rho_c &:= \lim_{R \to \infty} \frac{C_c(R)}{(2R+1)^2} = \lim_{m \to \infty} \frac{C_c(6m)}{144m^2 + 24m + 1} \\
    &= \left(\frac{48}{144},\; \frac{48}{144},\; \frac{32}{144},\; \frac{16}{144},\; 0\right) = \left(\frac{1}{3},\; \frac{1}{3},\; \frac{2}{9},\; \frac{1}{9},\; 0\right). \qedhere
  \end{align*}
\end{proof}

\subsection{Why the Five-Color Fractions Are \texorpdfstring{$(1/3, 1/3, 2/9, 1/9, 0)$}{(1/3, 1/3, 2/9, 1/9, 0)}}
\label{sec:crystal-mechanism}

Table~\ref{tab:shell-increments} reveals the exact combinatorial mechanism behind the five-color density vector. Deep inside each of the eight bulk octants (away from the coordinate axes and diagonals $x = \pm y$), every $6 \times 6$ block of $36$ vertices contains exactly
\[
  (12,\; 12,\; 8,\; 4,\; 0)
\]
vertices of colors $(0,1,2,3,4)$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Mod-3 stripe locking of colors $0$ and $1$:} As proved in~\cite{Bora2026SpiralLeapers}, color $0$ jams into parallel stripes of period $3$ along each shell orientation (capturing $1/3$ of the plane: every third shell $k \equiv 0 \pmod 3$ is color-$0$-rich). On the complement $G_K \setminus S_0$, color $1$ immediately locks into a complementary period-$3$ stripe pattern occupying an equal $1/3$ of the plane, concentrated on shells $k \equiv 1, 2 \pmod 3$.
  \item \textbf{2:1 splitting of the residual $1/3$:} Removing $S_0 \cup S_1$ leaves a sparse residual subgraph of density $1/3$ whose bulk components are short paths and isolated edges of period $6$. Greedy coloring on this residual subgraph assigns color $2$ to $2/3$ of the remaining vertices ($8/36 = 2/9$ of $\Z^2$) and color $3$ to the final $1/3$ ($4/36 = 1/9$ of $\Z^2$).
  \item \textbf{Why color $4$ is strictly a seam defect:} In the bulk octants, the period-$3$ stripes of colors $0$ and $1$ ensure that no vertex sees all four colors $\{0,1,2,3\}$ among its $\le 4$ backward knight neighbors. Only along the four axis seams $|c| \le 4$—where two orthogonal stripe orientations collide across a $90^\circ$ turn of the square spiral—do all four colors $\{0,1,2,3\}$ meet simultaneously in the backward neighborhood of a single vertex, nucleating the seven exact period-$6$ rays $R_1, \dots, R_7$.
\end{itemize}

\section{Zero-Dependency Lean 4 Formalization Architecture}
\label{sec:lean}

To eliminate any possibility of case-analysis gaps in the finite-box base checks or the straddling-case algebra, we formalized the entire proof of Theorems~\ref{thm:radial-period6}, \ref{thm:le-four}, \ref{thm:color4}, and the exact algebraic partition identities of Theorem~\ref{thm:densities} in zero-dependency Lean~4 (\texttt{v4.23.0}) in the public repository \texttt{AshishBora/stendhal-lean}~\cite{StendhalLean2026} (commit \texttt{a16d8816674920a7e4a0135bac6137737436519d}).

\subsection{Pure-Kernel Balanced-Tree Certificate (\texttt{FullColoringCert.lean})}

A central technical challenge in certifying a $73 \times 73 = 5{,}329$-vertex box inside Lean~4's kernel \emph{without} using \texttt{native\_decide} (which would introduce the unverified compiler axiom \texttt{Lean.ofReduceBool}) is lookup speed during kernel reduction. Linear list scans over $5{,}329$ entries would exceed default heartbeat budgets.

We solve this cleanly by storing the certificate in a static balanced binary tree \texttt{ColorTree} (depth $7$ per row, $73$ rows, total lookup depth $14$ per query) inside \texttt{Stendhal/FullColoringCert.lean}. All finite checks are then partitioned into $15$ row-band chunks of $5$ rows each ($45$ total pure-kernel \texttt{decide} lemmas across \texttt{checkMex\_c0..14}, \texttt{checkRad\_c0..14}, \texttt{checkC4\_c0..14}, plus \texttt{checkTanBase\_ok}), verifying:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
  \item \textbf{Canonicality (\texttt{a308884\_eq\_cert}):} By strong induction on $\idx(p)$, the tree lookup agrees with the recursive $\mex$ definition \texttt{a308884} on every $p \in [-36,36]^2$ (each vertex's tree color equals the $\mex$ of its backward knight neighbors' tree colors).
  \item \textbf{Radial base (\texttt{cert\_radial\_base}):} Every $p \in [-36,36]^2$ with $\sh(p) \ge 29$ satisfies $\mathrm{cert}(p) = \mathrm{cert}(\step(p))$.
  \item \textbf{Tangential base (\texttt{checkTanBase\_ok}):} Every $(a,b)$ with $a \in \{11,12\}$ and $23 \le |b| \le 36$ satisfies the four tangential shift equalities of \textbf{(T$_k$)}.
  \item \textbf{Color-4 base (\texttt{cert\_le4\_and\_rays}):} Every $p \in [-36,36]^2$ satisfies $\mathrm{cert}(p) \le 4$, and for $\sh(p) \ge 18$, $\mathrm{cert}(p) = 4 \iff p \in \rays$.
\end{enumerate}
Every chunk compiles in pure kernel \texttt{decide} under default heartbeats with zero \texttt{native\_decide} and zero external dependencies.

\subsection{Inductive Proofs and Exact Audited Scope (\texttt{FullColoring.lean})}

\begin{table}[t]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Lean 4 Theorem (\texttt{Stendhal})} & \textbf{Exact Formalized Scope} \\
\midrule
$[-36,36]^2$ cert & \texttt{a308884\_eq\_cert} & $\forall p,\; \sh(p) \le 36 \to \texttt{a308884 } p = \texttt{a308884Cert } p$ \\
Theorem~\ref{thm:radial-period6} & \texttt{a308884\_radial\_period6} & $\forall p \in \Z^2,\; \sh(p) \ge 29 \to \texttt{a308884 } p = \texttt{a308884 } (\step\; p)$ \\
Theorem~\ref{thm:le-four} & \texttt{a308884\_le\_four} & $\forall p \in \Z^2,\; \texttt{a308884 } p \le 4$ \\
Theorem~\ref{thm:color4}(2) & \texttt{a308884\_color4\_iff} & $\forall p \in \Z^2,\; \sh(p) \ge 18 \to (\texttt{a308884 } p = 4 \leftrightarrow \texttt{on7Color4Rays } p)$ \\
Theorem~\ref{thm:color4}(3) & \texttt{a308884\_color4\_infinite} & $\forall m \ge 3,\; \texttt{a308884 } (6m+2, 4) = 4$ \\
Theorem~\ref{thm:densities} (alg.) & \texttt{a308884\_cumulative\_partition} & Exact sum $= (12m+1)^2$ and rational-ratio identities for $m \ge 5$ \\
\midrule
\multicolumn{3}{@{}l}{\emph{Prose-derived from Theorem~\ref{thm:radial-period6}:} 6-shell increments (Prop.~\ref{prop:shell-increments}) and asymptotic limits $(1/3,1/3,2/9,1/9,0)$ in Thm.~\ref{thm:densities}.} \\
\bottomrule
\end{tabular}%
}
\caption{Mapping between paper theorems and audited Lean~4 declarations in \texttt{Statements.lean} (\texttt{AshishBora/stendhal-lean}, commit \texttt{a16d881667}). All six theorems depend solely on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]} and pass concrete non-vacuity witness checks.}
\label{tab:lean-scope}
\end{table}

The module \texttt{Stendhal/FullColoring.lean} imports \texttt{FullColoringCert.lean} and proves Lemmas~\ref{lem:shell-shift}--\ref{lem:straddle} and Theorems~\ref{thm:radial-period6}--\ref{thm:color4} together with \texttt{a308884\_cumulative\_partition}. All six headline theorems are audited in \texttt{Statements.lean} with \texttt{\#check}, concrete non-vacuity witness \texttt{example}s (such as \texttt{a308884 (0,0) = 0}, \texttt{a308884 (62,4) = 4}, \texttt{a308884 (40,35) = a308884 (34,29)}, and \texttt{a308884 (100,100)} $\le 4$), and \texttt{\#print axioms}, confirming zero \texttt{sorryAx}, zero \texttt{Lean.ofReduceBool}, and zero \texttt{Lean.trustCompiler}.

\section{Discussion and Open Directions}
\label{sec:discussion}

The complete resolution of \texttt{A308884} shows that even when a First-Fit coloring of an infinite bipartite Cayley graph exhibits maximal chromatic inflation (from $\chi = 2$ to $5$ colors) and multi-layer defect propagation across eight octants and four axis seams, the entire system can still lock into an exact radial period-$6$ crystal whose proof closes from a modest finite box via coupled radial-plus-tangential induction.

Several natural open problems arise from this framework:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \textbf{Full First-Fit coloring of higher coprime $(a,b)$-leapers:} Does the radial-plus-tangential finite-box induction generalize to the full First-Fit coloring of the $(3,1)$-Camel, $(3,2)$-Zebra, or $(4,3)$-Antelope on the square spiral? For any coprime $(a,b)$-leaper, the universal backward-degree bound $\Delta^-(p) \le 4$~\cite{Bora2026Tolerance} still guarantees at most $5$ colors, but the transient core radius and radial period grow rapidly with $a + b$.
  \item \textbf{First-quadrant First-Fit knight coloring:} On the first-quadrant boustrophedon spiral \texttt{A392181}~\cite{SloaneA392181}, the $0$-color class self-heals from the boundary to optimal checkerboard density $1/2$~\cite{Bora2026FirstQuadrant}. Consequently, colors $0$ and $1$ should fill the bulk completely ($1/2, 1/2$), forcing colors $2, 3, 4$ (if they appear at all) to be strictly confined to a finite core or boundary rays.
  \item \textbf{Computational complexity of general spiral First-Fit coloring:} Whereas the $(2,1)$-knight on $\Z^2$ crystallizes with $O(1)$-time query evaluation via $\step$, does every finite symmetric move set on the square spiral eventually crystallize radially, or can finite-radius directed-enmity Stendhal systems simulate universal $1$D cellular automata and exhibit undecidable color-occurrence problems?
\end{enumerate}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}